\documentclass[a4paper,11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype}
\usepackage{booktabs,enumitem,fancyhdr,xcolor,tikz,needspace}
\usetikzlibrary{arrows.meta,calc,decorations.pathreplacing}
\usepackage[a4paper,left=27mm,right=27mm,top=26mm,bottom=29mm,headheight=16pt,headsep=8mm,footskip=11mm]{geometry}
\definecolor{ink}{HTML}{17374C}
\definecolor{accent}{HTML}{00665E}
\definecolor{umber}{HTML}{893F1F}
\definecolor{slate}{HTML}{445C6A}
\definecolor{wash}{HTML}{EDF4F4}
\usepackage[unicode,colorlinks,linkcolor=accent,citecolor=accent,urlcolor=accent,
pdftitle={The maximum size of an independent system of constant-free word equations in three variables},
pdfauthor={Rikuya Hamai}]{hyperref}
\setlist{leftmargin=2em,topsep=.35em,itemsep=.15em,parsep=0pt}
\allowdisplaybreaks[1]
\newtheoremstyle{main}{.73em}{.42em}{\itshape}{}{\bfseries\color{ink}}{.}{.5em}{}
\theoremstyle{main}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\def\step#1{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\eps}{\varepsilon}
\newcommand{\NN}{\mathbb N}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\V}{\mathcal V}
\newcommand{\IS}{\mathrm{IS}}
\def\pc#1{\mathbf p(#1)}
\def\pl#1{\Pi_{#1}}
\newcommand{\w}{\boldsymbol{\omega}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\gap}{\operatorname{gap}}

\newcommand{\mA}{\mathcal A}
\newcommand{\mB}{\mathcal B}
\newcommand{\mC}{\mathcal C}
\newcommand{\mS}{\mathcal S}

\def\doi#1{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\title{The maximum size of an independent system\\ of constant-free word equations in three variables}
\author{Rikuya Hamai}
\date{}
\makeatletter
\renewcommand{\@maketitle}{%
  \begingroup\centering
  {\fontsize{19}{23}\selectfont\bfseries\color{ink}\@title\par}
  \vspace{3.5mm}
  {\large\bfseries\@author\par}\smallskip
  {\small Department of Information Science and Technology, Kyushu University, Fukuoka, Japan\\
  \href{mailto:hamai.rikuya.226@s.kyushu-u.ac.jp}{hamai.rikuya.226@s.kyushu-u.ac.jp}\qquad
  \href{https://orcid.org/0009-0006-9575-3911}{ORCID 0009-0006-9575-3911}\par}
  \endgroup}
\makeatother
\renewenvironment{abstract}
  {\small\begin{list}{}{\leftmargin=1.5em\rightmargin=1.5em\topsep=1.2em}
   \item[]\textbf{Abstract.}\enspace}
  {\end{list}}
\begin{document}
\maketitle
\begin{abstract}
A system of word equations is independent if deleting any equation strictly enlarges its solution set.
For constant-free word equations in three variables over an alphabet of at least two letters, we prove that an independent system has at most four equations, or at most three if it has a nonperiodic common solution.
Both bounds are attained in the free monoid and the free semigroup. Every independent system of four equations is balanced, and each of its triples has a nonperiodic common solution.
For the upper bounds, we compare a hypothetical nonperiodic common solution with four witnesses of independence. Cutting the equations at pairs of prefixes with equal letter counts prevents two substitutions from identifying the same pair of interior prefixes. We use prefix weights to force such an identification in most cases. In the remaining case, comparing the first gap whose length is not divisible by a fixed integer gives opposite strict inequalities.
We also shorten the construction of the earlier version and prove by enumeration that each equation is uniquely shortest up to exchange of sides for the four specified witnesses.
\end{abstract}
\noindent{\small\textbf{Keywords.} Word equations, independent systems, nonperiodic solutions.\qquad
\par}
\section{Introduction}\label{intro}
Can three independent word equations in three variables have a nonperiodic common solution?
The question is implicit in the work of Culik II and Karhum\"aki~\cite{CK}, as noted in~\cite[Question~5]{KS}. Karhum\"aki posed it explicitly for the free semigroup in~\cite[Problem~3]{K}.
The construction in~\cite[Theorem~1]{H} answers it affirmatively. Four equations can be independent even when \emph{every} triple admits such a solution. Here we determine the two maxima.

We use the notation of Karhum\"aki and Saarela~\cite{KS}. Write $\IS(3)$ for the maximum size of an independent system in the free monoid and $\IS'(3)$ for the maximum under the additional requirement of a nonperiodic common solution. A subscript $+$ denotes the free semigroup.
\begin{theorem}\label{main}
For constant-free word equations on three variables over any alphabet of at least two letters,
\[
 \boxed{\IS(3)=\IS_+(3)=4,\qquad \IS'(3)=\IS'_+(3)=3.}
\]
\end{theorem}
The example in~\cite{H} rules out the conjectured values $3$ and $2$, respectively. The previously known upper bounds were $18$ in general~\cite[Theorem~3]{S19} and $17$ with a nonperiodic common solution~\cite[Theorem~7.2]{NS}. The present paper proves the matching upper bounds announced in~\cite[\S5]{H} and replaces the construction of that version by four shorter equations.

\subsection*{Terminology}
Let $\V=\{x,y,z\}$ and let $\Sigma$ be the alphabet of values. We write $\eps$ for the empty word and include $0$ in $\NN$. A constant-free equation $E$ has the form $U=V$ with $U,V\in\V^*$. It is nontrivial if $U\ne V$ as words. A substitution is a morphism $h:\V^*\to\Sigma^*$, often written as the triple $(h(x),h(y),h(z))$. It solves $E$ if $h(U)=h(V)$. In the semigroup setting both sides and all variable images must be nonempty.

A substitution is \emph{periodic} if its images belong to $w^*$ for some $w\in\Sigma^+$. Otherwise it is \emph{nonperiodic}. For a system $\mathcal E$, a \emph{witness} for $E\in\mathcal E$ solves every equation of $\mathcal E$ except $E$, which it fails. Independence means that each equation has a witness. These same witnesses work in every subsystem for the equations retained.

For a letter $T$, let $|U|_T$ count its occurrences in $U$ and let $\pc U$ be the column of these counts. An equation is \emph{balanced} if $\pc U=\pc V$. Every periodic substitution solves every balanced equation.

\begin{proof}[Proof of Theorem~\ref{main}]
Proposition~\ref{construction} supplies both lower bounds. The upper bounds follow from two results in the monoid, balance in Section~\ref{planes} and the obstruction proved in Sections~\ref{planes}--\ref{finish}. By Proposition~\ref{obstruction}, four independent equations have no nonperiodic common solution. If five equations were independent, every four would be independent and hence balanced by Lemma~\ref{balance}. A witness for any one of the five would then have to be nonperiodic, and it would solve the other four. This contradicts Proposition~\ref{obstruction} and excludes larger systems as well. The same upper bounds apply in the semigroup since its witnesses and common solutions remain valid in the monoid.
\end{proof}
\begin{corollary}\label{extreme}
In either domain, every independent system of four equations is balanced. Its common solutions are precisely the periodic substitutions, and each of its four triples has a nonperiodic common solution.
\end{corollary}
\begin{proof}
By Lemma~\ref{balance} all four equations are balanced. Hence every periodic substitution solves the system, and Theorem~\ref{main} excludes other solutions. Each triple is solved by the nonperiodic witness for the omitted equation.
\end{proof}

\step{Why five substitutions matter}
The construction in Section~\ref{lower} has four witnesses, each solving the other three equations. Could a fifth substitution be nonperiodic and solve them all?
To rule this out for an arbitrary independent quadruple, we cut each equation into balanced pieces and keep a piece where its witness fails. Two of the five substitutions can no longer agree on which interior prefixes to equate. In Section~\ref{comparisons} we develop two ways to select these prefixes, by counting occurrences and by assigning weights. We then treat a common choice of one variable in Section~\ref{pivot}. The remaining cases depend on whether the pairs of variables at the two ends of an equation are different (Section~\ref{cross}) or equal (Sections~\ref{equal}--\ref{finish}).
\section{Four equations and four witnesses}\label{lower}
To make each witness fail one equation, fix the images of $x,y$ to be different letters and vary the image of $z$. During the calculation we denote the two letters by $x,y$ themselves. Renaming them $a,b$ at the end gives substitutions into $\Sigma^+$.
Put
\[
 Q(t)=ty,\qquad F(t)=tQ(t)t=t^2yt,\qquad
 A=x,\quad B=F(A),\quad C=F(B),\quad D=F(C).
\]
The four lengths of the images of $z$ are $1,4,13,40$. The choice $Q(t)=ty$, $A=x$ is the nonempty variant suggested by Nowotka and Saarela~\cite[Example~10]{NS18}. Relative to~\cite[\S3]{H} we omit the initial $x$ of the separator $xty$ and change the seed from $xy$ to $x$.

\step{The end values}
Put $m=F(t)$ and $s=F(m)$. In the construction of Nowotka and Saarela~\cite[Lemma~9]{NS18} as used in~\cite[Lemma~3.1]{H}, replace the central fixed factor $m$ on each side by $z$. This gives the shorter equation
\begin{equation}\label{G}
 G_m\colon\quad F(z)Q(m)zQ(z)F(m)=F(m)Q(z)zQ(m)F(z).
\end{equation}
It holds at $z=t,m,s$. For $z=t$, substitute $s=mQ(m)m$ and cancel the common prefix $mQ(m)$ and suffix $Q(m)m$. The remaining equality $tQ(t)m=mQ(t)t$ follows from $m=tQ(t)t$. At $z=m$ the factors agree directly. At $z=s$ both sides are $sQ(s)sQ(m)sQ(s)s$.

\step{The middle values}
To exclude $B$ and $C$ separately we want a single equation $\Phi(u,v)$ that holds for a step forward $(t,F(t))$ and two steps back $(F^2(t),t)$ but can fail for one step back $(F(t),t)$. Write $u_i=F^i(u)$, $v_i=F^i(v)$. With the same insertion positions as in~\cite[\S3.3]{H} and the shortened separator, take the following two words as the sides of $\Phi(u,v)$.
\begin{equation}\label{phi}
\begin{aligned}
 L(u,v)&=u_2u_2\,y\,v u_1\,y\,u_1v_2\,y\,u u_1\,y\,v u_2\,y\,u_1u_1\,y\,u v_2\,y\,v_2,\\
 R(u,v)&=v_2v_2\,y\,u u_1\,y\,u_1u_2\,y\,v u_1\,y\,u v_2\,y\,u_1u_1\,y\,v u_2\,y\,u_2 .
\end{aligned}
\end{equation}
Each side has $44$ copies of $u$, $29$ of $v$ and $36$ further letters $y$. Put $T=F(D)$. Expanding $F(w)=wwyw$ in~\eqref{phi} and regrouping gives
\begin{align*}
 L(x,B)=R(x,B)&=DD\,y\,xB\,y\,BC\,y\,BB\,y\,xD\,y\,D,\\
 L(C,x)=R(C,x)&=TT\,y\,xD\,y\,DC\,y\,CD\,y\,xT\,y\,T.
\end{align*}
The two regroupings can be checked locally. In the first line the prefix on the left and the suffix on the right reduce to
\[
 CCy(BByB)=D,\qquad (BByB)CyC=D .
\]
In the second line the suffix on the left and the prefix on the right reduce to
\[
 DDy(CCyC)=T,\qquad (CCyC)DyD=T .
\]
The remaining middle factors agree since $CCyDD=DCyCD$, by expanding the first $D$ on each side. Substituting $t$ for $x$ with $y$ fixed commutes with $F$, so both identities hold with any starting word $t$. Also $L(t,t)=R(t,t)$ term by term.

\begin{proposition}\label{construction}
The four equations
\[
 E_A=G_C,\qquad E_B=\Phi(C,z),\qquad
 E_C=\Phi(z,B),\qquad E_D=G_B
\]
are independent. Every triple has a nonerasing nonperiodic common solution.
\end{proposition}
\begin{proof}
For each $W\in\{A,B,C,D\}$ set $z=W$. The preceding identities give the twelve off-diagonal equalities in Table~\ref{checks}. For example, $E_B$ uses $(C,A)=(F^2(A),A)$, $(C,C)$ and $(C,D)=(C,F(C))$. Both middle failures compare the same words $L(C,B)$ and $R(C,B)$. Their prefixes are $DDyCC\,y$ and $DDyCC\,x$. Indeed $L(C,B)$ starts with $TT$, whereas $R(C,B)$ starts with $DDyCD$, and $D=CCyC$. For the two end failures the corresponding prefixes are $BB\,x$ versus $BB\,y$, and $CC\,y$ versus $CC\,x$. Thus each substitution fails exactly its own equation. Since $x,y$ have distinct one-letter images, the witnesses are nonperiodic.
\end{proof}
\begin{table}[htb]
\centering
\begin{tabular}{@{}ccrrrr@{}}
\toprule
Equation & Side length & $z=A$ & $z=B$ & $z=C$ & $z=D$\\
\midrule
$E_A$ & 61  & $9$    & $=$   & $=$   & $=$ \\
$E_B$ & 637 & $=$    & $108$ & $=$   & $=$ \\
$E_C$ & 196 & $=$    & $=$   & $108$ & $=$ \\
$E_D$ & 25  & $=$    & $=$   & $=$   & $27$\\
\bottomrule
\end{tabular}
\caption{Lengths before substitution. An equality sign means that the two words coincide. A number in the last four columns is the first unequal position, counted from one.}
\label{checks}
\end{table}
The longest side has length $637$, compared with $1245$ in~\cite{H}. The script \texttt{verify.py} reproduces Table~\ref{checks}. For these four fixed witnesses each equation is shortest possible and is unique up to exchange of sides (Appendix~\ref{shortest}).

\section{From four equations to five planes}\label{planes}
We work in the free monoid until the end of the proof. We may restrict the output alphabet to the finitely many letters occurring in the substitutions under consideration. Call two substitutions equivalent if they solve the same constant-free equations. In particular, applying an injective morphism to the output gives an equivalent substitution. Two noncommuting words form a code, meaning that different sequences of the words have different concatenations. To see this, whenever the shorter is a prefix of the longer, delete that prefix from the longer. The new pair still does not commute and the replacement of one generator by the product of the two generators is injective. Induction on total length reduces to a prefix code.

\subsection{Binary representatives and gaps}\label{normal}
From here on $A,B,C$ denote a permutation of the three variables whenever we discuss a pivot. A commuting pair in a nonperiodic triple can be written as powers of one word, by cancelling the shorter prefix successively in the commutation equation. This word and the remaining image do not commute. Thus, in some variable order, the triple has a representative
\begin{equation}\label{comm}
 (a^p,a^q,b),\qquad p,q\ge0,\qquad \gcd(p,q)=1.
\end{equation}
Here the greatest common divisor is absorbed in the base word. This includes erasure of one variable.

We use the classification of Budkina and Markov~\cite{BM} in the form of Saarela~\cite[Theorem~5.1]{S24}, also stated in~\cite[Theorem~7]{S26}. Every nonperiodic solution of a nontrivial equation has, up to permutation, a representative of the form~\eqref{comm} or the following form. In an ordering $A,B,C$ of the variables, call $A$ the \emph{pivot} and write
\begin{equation}\label{normalform}
 \begin{gathered}
 h(A)=a,\qquad
 h(T)=a^{l_T}b\Big(\prod_{s=1}^{n_T-1}a^{k_s}b\Big)a^{r_T}
 \quad(T=B,C),\\
 n_T=|h(T)|_b\ge1,\qquad
 \min(l_B,l_C)=\min(r_B,r_C)=0 .
 \end{gathered}
\end{equation}
The integers $l_T,r_T$ are the margins. The \emph{gap word} $\gap_h(T)=k_1\cdots k_{n_T-1}$ is a word over $\NN$. For instance, $abb a^2b$ has margins $(1,0)$ and gap word $(0,2)$, while $aba^2$ has empty gap word. A zero gap is one letter. Set
\[
 B_m(n)=b(a^mb)^{n-1}\qquad(n\ge1).
\]
We need the following restrictions in~\eqref{normalform}.
\begin{enumerate}[label=(\roman*)]
\item If one gap word is empty, say that of $B$, all gaps of $C$ are at least $l_B+r_B$, with one possible exception pattern. In that pattern $l_B,r_B>0$, $l_C=r_C=0$ and
\begin{equation}\label{short}
 \gap_h(C)=L(kL)^{n-1},\quad n\ge2,\quad
 \max(l_B,r_B)\le k<l_B+r_B,
\end{equation}
where every letter of $L$ is at least $l_B+r_B$. The word $L$ may be empty.
\item If both gap words are nonempty, all gaps have one value $m\ge\max(l_B,r_B,l_C,r_C)$ and $\gcd(n_B,n_C)=1$. We call this the double-power case.
\end{enumerate}
More precisely, BM1 with no $b$ in the third image and BM2 are covered by~\eqref{comm}. The other instances of BM1, BM3 and BM6 give (i), with~\eqref{short} coming from BM6. BM4 and BM5 give (ii). Positive $p,q$ in~\eqref{comm} can also be read with the third variable as pivot and gap value zero after exchanging output letters. We will sometimes use other equivalent representatives and will specify which restrictions they retain.

\subsection{Two tests using prefix polynomials}
Let $N_h$ be the $3\times2$ matrix whose row at $T$ is $(|h(T)|_a,|h(T)|_b)$. Its column space $\pl h\subseteq\QQ^3$ is a plane for every representative above. We use the prefix polynomials of Saarela~\cite[Theorems~3.1 and 5.3]{S15} and Holub and \v{Z}emli\v{c}ka~\cite[Lemma~20]{HZ}. We give the argument to include erasures and to reuse the same identity for signed weights.

\begin{lemma}\label{planeslemma}
\begin{enumerate}[label=(\alph*)]
\item Two binary solutions of a common nontrivial equation whose count matrices span the same plane are equivalent.
\item If two nontrivial equations have binary common solutions on infinitely many distinct planes, they have the same nonperiodic solutions.
\end{enumerate}
\end{lemma}
\begin{proof}
We test a second equation by polynomial minors. Whether these vanish after specialization depends only on the plane. For $E=(U,V)$ use commuting indeterminates $\boldsymbol s$ and form the row
\[
 Q_{E,T}=\sum_{U=P T S}\boldsymbol s^{\pc P}
       -\sum_{V=P T S}\boldsymbol s^{\pc P}\qquad (T\in\V).
\]
Write $Q_E|_h$ for the specialization $\boldsymbol s^\nu\mapsto\boldsymbol t^{N_h^{\mathsf T}\nu}$ with two indeterminates $\boldsymbol t$. Splitting a prefix in the output just before a letter $c$ into complete images and a partial image gives
\begin{equation}\label{prefix}
 Q_{h(U)=h(V)}=(Q_E|_h)P_h,\qquad
 (P_h)_{T,c}=\sum_{h(T)=R c S}\boldsymbol t^{\pc R}.
\end{equation}
The row on the left is zero exactly when the two output words agree. Indeed, setting both indeterminates equal to a single $t$ reads each letter at each position. The matrix $P_h$ has rank two over the rational function field, since $P_h(1,1)=N_h$ has rank two.

If $E$ is nontrivial, $Q_E|_h\ne0$. Cancel a common prefix, removing a monomial factor. The remaining words start differently or one is empty. At most one variable can be erased. If a word starts with a run of this erased variable, the length of that run contributes an uncancelled constant term in its component. Otherwise use the component of the first nonerased variable of a nonempty side.

If $h$ solves $E$, the nonzero row $Q_E|_h$ therefore spans the one-dimensional left kernel of $P_h$. By~\eqref{prefix}, a second equation $F$ holds precisely when all two-row minors of $Q_E,Q_F$ vanish after specialization. Whether two exponents coincide after specialization depends only on whether their difference is orthogonal to $\pl h$. This proves (a). A nonzero polynomial can vanish under such specializations on only finitely many planes. At least two exponents from its finite support must coincide, and each nonzero difference determines just one plane. Under (b) all the minors are therefore zero before specialization. Apply the test to the binary representatives of the nonperiodic solutions of either equation.
\end{proof}

\subsection{Balance and the five substitutions}
Harju and Nowotka~\cite{HN} proved balance for independent systems of at least two equations with a nonperiodic solution in the free semigroup. At size four we can deduce balance before assuming such a solution.
\begin{lemma}\label{balance}
In an independent system of four equations all equations are balanced and all witnesses are nonperiodic.
\end{lemma}
\begin{proof}
An unbalanced equation would confine the other three witnesses to one plane, leaving too little room to distinguish their equations. Let $d_i=\pc{U_i}-\pc{V_i}$ and let $h_i$ witness $E_i$. Suppose some equation is unbalanced, say $d_1\ne0$. Any nonperiodic witness among $h_2,h_3,h_4$ has, after normalization, plane $d_1^\perp$. By Lemma~\ref{planeslemma}(a) there is at most one. If all three are periodic, let $e_j$ be their exponent columns. The matrix $(d_i^{\mathsf T} e_j)_{2\le i,j\le4}$ is diagonal with nonzero diagonal, although the three $e_j$ lie in $d_1^\perp$. This is impossible.

Otherwise let $h_2$ be nonperiodic. The periodic witness $h_3$ forces $d_3\ne0$. Both $d_1,d_3$ annihilate $\pl{h_2}$, so they are proportional. Then $h_3$ cannot solve $E_1$ and fail $E_3$. This proves balance, which rules out periodic witnesses.
\end{proof}

To prove the upper bound for systems with a nonperiodic common solution, we use balance once more. It lets us cut each equation without losing the four witnesses.
\begin{proposition}\label{obstruction}
In the free monoid, four independent constant-free word equations in three variables cannot have a nonperiodic common solution.
\end{proposition}
We prove Proposition~\ref{obstruction} by contradiction in the remainder of this section and Sections~\ref{comparisons}--\ref{finish}. Assume that such a solution $h_0$ exists and choose witnesses $h_1,\ldots,h_4$. By Lemma~\ref{balance} they too are nonperiodic. The incidence rule is
\begin{equation}\label{inc}
h_i\text{ solves }E_j\quad\Longleftrightarrow\quad i\ne j
 \qquad (0\le i\le4,\ 1\le j\le4).
\end{equation}
Any three substitutions share an equation. Four share one exactly when they include $h_0$. Two equations share three substitutions. Choose representatives as in Section~\ref{normal}. Their five planes are distinct by Lemma~\ref{planeslemma}(a), since two substitutions share an equation but differ on another. By part (b) no two equations in~\eqref{inc} admit infinitely many distinct planes of common solutions, since a nonperiodic witness separates them.

Split each equation at every pair of prefixes of equal count vector and keep a piece on which its own witness fails. Each pair of corresponding pieces has equal image lengths under every substitution, so a solution of the whole equation solves each piece separately. Hence~\eqref{inc} persists, and the retained pieces are nontrivial. We call the resulting equations \emph{reduced}. Lemma~\ref{planeslemma}(b) still excludes infinitely many common solution planes for any two of them, since their witnesses still distinguish them. Their first letters differ, as do their last letters. The following observation will apply repeatedly.
\begin{lemma}\label{nocut}
Let $P,Q$ be prefixes on opposite sides of a reduced equation. If two of the five substitutions each map $P,Q$ to equal words, then both prefixes are empty or both are entire sides.
\end{lemma}
\begin{proof}
The vector $\pc P-\pc Q$ is orthogonal to two distinct planes, hence zero. Reduction excludes every interior cut.
\end{proof}

\section{Comparing prefixes}\label{comparisons}
\subsection{Restrictions from the two ends}
There is at most one member of~\eqref{inc} with commuting images of any specified pair. Indeed, for~\eqref{comm} split a side at each $z$. The $z$ counts must match, and in each corresponding interval the values $p\#x+q\#y$ must agree. Two different ratios $p:q$ would make all these equalities identities for the two equations shared by the two substitutions. Every positive ratio would then work, giving infinitely many distinct planes. Equal ratios give equivalent substitutions. If two members erase different variables, both commute on that pair. If both erase the same variable, take either pair containing it. Thus there is at most one erasing member.

Each reduced equation uses all three variables. Otherwise its four solutions would have to commute on the two variables used, by the code property. In a nonerasing representative from Section~\ref{normal}, there is exactly one pair of images beginning alike, and one ending alike. Any two equations share a nonerasing representative. Hence the unordered pair of initial variables is the same for all four equations, and so is the unordered pair of final variables. We call these the \emph{end pairs}. An erased variable must belong to both pairs by the code property.

We adapt the comparison of the ends and of internal powers in Nowotka and Saarela~\cite[Lemmas~22, 24 and 26]{NS18}. With pivot $A$ in~\eqref{normalform}, delete $A$ and read the remaining occurrences of $B,C$ in order. We call this the projection. Its two sides start differently. Otherwise the positions of the first $b$ would give equal initial runs of $A$ and then identical first variables in the original equation. For example, starts $A^tB$ and $C$ force $l_B=0$, $l_C=t$, by comparison up to the first $b$. Reversal determines the trailing margins. Thus a shared equation fixes all margins for a fixed pivot. Between consecutive occurrences $T,T'$ in the projection, the factor $TA^jT'$ contributes the external gap
\begin{equation}\label{outer}
 r_T+j+l_{T'}
\end{equation}
between their two internal gap words. These lists and the two end runs of $a$ determine the entire output.

\begin{lemma}\label{ratio}
For given pivot, margins and $m$, at most one member of~\eqref{inc} has all its internal gaps equal to $m$ (empty lists allowed). At most one double-power member is possible for a given pivot, even if $m$ is unspecified.
\end{lemma}
\begin{proof}
Only the ratio $n_B:n_C$ can affect which equations hold. Indeed, cut the lists at the external gaps different from $m$. The sequence of these gaps and the two end runs are independent of $n_B,n_C$. If the sequences or the end runs disagree, no ratio works. Between consecutive cuts, including the two end intervals, matching the numbers of $b$'s gives homogeneous linear equalities in $n_B,n_C$. Equal ratios yield the same answers. Two different ratios again allow every positive ratio in two shared equations. The planes are distinct since their intersections with the coordinate plane $A=0$ are spanned by $(0,n_B,n_C)$ in the order $A,B,C$.

In the double-power case the first external gap on either side must be $m$. Otherwise the first gap different from $m$ on that side follows just $n_B$ or $n_C$ copies of $b$. On the other side the count would be a sum including the other number at least once. This is impossible for two coprime integers greater than one. The same holds at the last external gap. Thus a shared equation fixes $m$ as well.
\end{proof}

\subsection{Fixing two images}
In the construction all four witnesses fix the same two variables. Including $h_0$ in such a group of four would give four distinct solutions of a single equation in one unknown. This forces infinitely many solutions, with a form that prevents independence.
\begin{lemma}\label{anchor}
\begin{enumerate}[label=(\alph*)]
\item Four members including $h_0$ cannot share the same two noncommuting images on a fixed pair of variables, even after taking equivalent representatives.
\item For a fixed order of the variables, at most two members have representatives $(a,b,w)$ with $w\in\{a,b\}^*$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Fix the two images as constants, as in Nowotka and Saarela~\cite[proof of Lemma~23]{NS18}. The remaining variable is now the only unknown. The equation shared by the four members is still nontrivial. Indeed, a fresh symbol for the unknown separates successive blocks of constants, and the two fixed words form a code within each block. The four remaining images are distinct by~\eqref{inc}. A finite solution set of a one-variable equation has size at most three~\cite[Theorem~7.1]{NS}. Thus the solution set here is infinite and equals $(uv)^*u$ for some primitive $uv$ by the result of Laine and Plandowski~\cite{LP} stated in~\cite[Theorem~2.9]{NS}. A primitive word is a nonempty word that is not a proper power.

At least three of the four exponents are positive. Only $h_0$ is not a witness, so we can choose a witness $h_j$ among those three. Its own equation $E_j$ holds for two other positive exponents. It then holds throughout $(uv)^+u$ by the one-variable intersection lemma~\cite[Lemma~1]{DP}, in the form~\cite[Lemma~2.10]{NS}. This contradicts the choice of $h_j$.

(b) Suppose three members have the indicated form. A fourth with noncommuting images of $x,y$ lets us encode $a,b$ by those two images in all three. If $h_0$ is among the three, such a fourth exists by uniqueness of the commuting pair. If $h_0$ is outside and noncommuting on $x,y$, take it as the fourth. Both possibilities contradict (a).

It remains that $h_0=(a^p,a^q,b)$. Take an equation shared with one of the three. If $p,q>0$, recode $(a,b,w)$ by $a\mapsto a^p$, $b\mapsto b^q$. Between corresponding $z$'s the coded lengths agree by $h_0$, including the end intervals. Thus all copies of the coded $w$ are aligned, and decoding the intervals forces the two original sides to be identical. If $p=0$, their projections onto $y,z$ agree by $h_0$. Choose one of the three with $b$ in $w$ (otherwise $x,z$ would commute for all three) and an equation it shares with $h_0$. The next projected variable and the position of the first $b$ in its image are known. Its position in the output therefore determines the preceding run of $x$'s. Continuing recovers the entire side, again impossible. The case $q=0$ is symmetric.
\end{proof}

\Needspace{11\baselineskip}
\subsection{Order in a projection}
Projecting away $A$ can introduce a meeting of count vectors that was absent in the reduced equation. The margins control what happens on the next step.
\begin{lemma}\label{order}
Consider a reduced equation with a solution of the form~\eqref{normalform}. Suppose the counts of $B,C$ on the two sides agree after $t$ projected letters at an interior index. Let $T,S$ be the letters just read and $T',S'$ the next ones, on the first and second sides respectively. The excess $\delta$ of $A$'s on the first side up to and including $T$ over the second up to and including $S$ satisfies
\[
 \delta=r_T-r_S\ne0,\qquad \delta(l_{T'}-l_{S'})<0 .
\]
\end{lemma}
\begin{proof}
The last $b$'s of the two current images have the same index among the output $b$'s. Their end positions differ by $r_T-r_S$ and also by $\delta$. Equality would contradict reduction. Suppose $\delta>0$. The second side has fewer than $\delta$ copies of $A$ before $S'$, since otherwise it could catch up with the first side in count vector. Comparing up to the next $b$ now gives $l_{T'}<l_{S'}$. Interchange the sides for $\delta<0$.
\end{proof}

If both leading or both trailing margins vanish, there is no interior meeting. If the nonzero margins all belong to one letter, any meeting has $T'=S$, $S'=T$. The difference of the counts of $B$ then has the same strict sign just before and just after the meeting, as in Figure~\ref{meet}. In either case, if the first projection starts with $B$ against $C$, its $B$ count is never smaller.
\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1.38cm,y=.64cm,>=Latex]
 \draw[->,slate] (0,0)--(0,2.86) node[left]{$\# B$};
 \draw[->,slate] (0,0)--(4.52,0) node[right]{$t$};
 \foreach \k in {1,2,3,4}{
   \draw[slate!23] (\k,0)--(\k,2.3);
   \node[below,slate] at (\k,-.09){\small$\k$};}
 \foreach \k in {1,2}{
   \draw[slate!23] (0,\k)--(4.3,\k);
   \node[left,slate] at (0,\k){\small$\k$};}
 \draw[line width=1.25pt,accent] (0,0)--(1,1)--(2,1)--(3,2)--(4,2);
 \draw[line width=1.1pt,umber,densely dashed] (0,0)--(1,0)--(2,1)--(3,1)--(4,2);
 \fill[ink] (2,1) circle[radius=2.35pt];
 \draw[slate,<-] (2,1.16)--(2,2.2) node[above,ink]{$\delta=-1$};
 \draw[accent,line width=1.25pt] (5.15,2)--(5.65,2) node[right,ink]{$BCBC$};
 \draw[umber,line width=1.1pt,densely dashed] (5.15,.66)--(5.65,.66) node[right,ink]{$CBCB$};
\end{tikzpicture}
\caption{Deleting $A$ from $BCBCA=ACBCB$ at $(A,B,C)=(a,aba,b)$. The two prefixes $BC$ and $ACB$ have the same projected counts at $t=2$. Only the second contains $A$.}
\label{meet}
\end{figure}

\subsection{Weights from ordered pairs}
For a balanced equation $E=(U,V)$ let $[x,y]_E$ be the number of pairs of positions $i<j$ with letters $x,y$ in $U$, minus the corresponding number in $V$. The letters need not be adjacent. Balance makes the bracket antisymmetric. In the situation just described, $[B,C]_E>0$ since the $j$th $B$ occurs no later in the first projection and the first $B$ occurs strictly earlier. Define
\begin{equation}\label{area}
 D(E)=\big([y,z]_E,[z,x]_E,[x,y]_E\big)^{\mathsf T}.
\end{equation}
For every binary solution $h$ with a plane, $D(E)\in\pl h$. Indeed, count $a$ before $b$ in both outputs. Contributions inside a single image cancel by balance. The remaining difference is the dot product of $D(E)$ with the cross product of the two columns of $N_h$. It vanishes since the words agree.

In particular, if two of the four vectors $D(E_j)$ are nonzero, they span the same line. Both lie on the intersection of two shared planes, and every member of~\eqref{inc} solves at least one of the two equations. Thus the line lies in all five planes.

A vector $\w=(X,Y,Z)^{\mathsf T}$ assigns weights to $x,y,z$. Denote the sum on a word $P$ by $\wt(P)=\w^{\mathsf T}\pc P$. If $\w\in\pl h$, choose output weights $\lambda_a,\lambda_b$ with $N_h\lambda=\w$. Then each prefix has the same weight as its image.
\begin{lemma}\label{height}
If a rational weight vector belongs to two distinct solution planes of an equation, the multiset of prefix weights just before the occurrences of each variable is the same on both sides.
\end{lemma}
\begin{proof}
Clear denominators of the input weights and both pairs of output weights by one scaling. In~\eqref{prefix} substitute $s_T=t^{\omega_T}$ and, for each solution, use $t^{\lambda_a},t^{\lambda_b}$ in its image matrix. The same row of Laurent polynomials annihilates both matrices. At $t=1$ the columns taken together span dimension three, hence they do so over $\QQ(t)$. The row vanishes. Reading its coefficients gives the assertion.
\end{proof}

We record how to use the \emph{first} maximum. For a weighted word $w$ write $K(w)$ for its greatest prefix weight, including the empty prefix. Let $M_T$ be the greatest weight immediately after $T$ in the original word. In the image the greatest height within copies of $h(T)$ is
\begin{equation}\label{peak}
 M_T+K(h(T))-\omega_T .
\end{equation}
If the first global maximum on both sides occurs in copies of the same $h(T)$, at the first such maximal copies, the positions within these copies are identical. Cancelling that fixed prefix of $h(T)$ aligns the images of the prefixes before the selected $T$'s. If a second solution selects the same occurrences, Lemma~\ref{nocut} applies. We shall also use this reasoning with a fixed two-letter block in place of $T$.

\section{A common pivot}\label{pivot}
The next proposition is used twice, once for each choice of end pairs. The proof has two steps. First we use the two fixed images test to leave just one distribution of the five members. Then we record where the gaps differ from a single value. This gives a shorter comparison in which two solutions must select the same occurrence.
\begin{proposition}\label{fixed}
The five members of~\eqref{inc} cannot all be represented as in~\eqref{normalform} with one fixed pivot $A$ if each has either an empty gap word on at least one of $B,C$ or two nonempty constant gap words of the same value with $\gcd(n_B,n_C)=1$.
\end{proposition}
\begin{proof}
Suppose three have an empty gap word on $B$. Choose a fourth to include $h_0$ among the four. In the three, replace $b$ by the part of the fourth image of $B$ from its first to its last $b$, inclusive. This coding fixes $a$ and is injective. The margins agree, so all four now agree on $A,B$, contrary to Lemma~\ref{anchor}(a). The same holds for $C$.

By Lemma~\ref{ratio}, the only possible distribution is two of each single type and one double-power member. Omit a witness of a single type and take its equation. Interchange $B,C$ if necessary. The four pairs of gap words solving it are
\begin{equation}\label{four}
 (m^{p-1},m^{q-1}),\quad (\eps,t_1),\quad(\eps,t_2),\quad(s,\eps),
 \qquad p,q\ge2,\quad\gcd(p,q)=1 .
\end{equation}
Each of $s,t_1,t_2$ contains a letter different from $m$ by Lemma~\ref{ratio}. Also $|t_1|\ne |t_2|$. Indeed, with the gap word of $B$ empty, equality of the two lists is a one-variable equation for the gap word of $C$. It starts with the unknown on one side and an external gap on the other. The latter side determines the unknown letter by letter for any given length, since its first unknown begins strictly later. Equal gap words would give identical representatives.

Stop the two projections at the first positive index where their counts agree, possibly the end. Truncate the gap lists just after the internal gaps of the last retained occurrence. For each pair in~\eqref{four} these two prefixes have equal lengths, so they agree. The truncated projections have no interior meeting.

\step{Retaining only the gaps different from $m$}
Form an auxiliary equation $J$ by writing $x,y$ for $B,C$ and inserting $z$ at every external gap different from $m$. In an output, record each original $b$ by $a$ and each gap different from $m$ by $b$. Thus a gap word starts its encoding with $a$, and each subsequent gap $g$ appends $a$ if $g=m$ and $ba$ otherwise. For instance $(m,0,m)$ with $m>0$ gives $aabaa$. The four solutions of $J$ so obtained are
\begin{equation}\label{aux}
 (a^p,a^q,b),\quad(a,T_1,b),\quad(a,T_2,b),\quad(S,a,b),
\end{equation}
where $T_i,S$ encode $t_i,s$. The equation is balanced since the projected counts agree and the first solution gives equal $z$ counts. Its bracket $[x,y]_J$ is nonzero by strict order up to the cut.

Orient $J$ with $x$ first on the left and $y$ first on the right. Its sides begin with $x^kz$ and $y^\ell z$ for some $k,\ell\ge1$. Indeed, in $(a,T_i,b)$ the side starting with $y$ has a $b$ inside its first image. The other side cannot match it inside a later copy of $T_i$, so must first use $z$. The argument with $(S,a,b)$ gives the other start. Thus $T_i$ starts with $a^kb$ and $S$ with $a^\ell b$. The first solution gives $kp=\ell q$, so $k\ge q$ and $\ell\ge p$.

By~\eqref{area} the vector $D(J)$ is proportional to $(p,q,-L)$ for some $L$. Its first two coordinates are proportional to $(p,q)$ by the first solution, and if both were zero, the relation $D(J)_y=|T_1|_a D(J)_x+|T_1|_bD(J)_z$ from $(a,T_1,b)$ would force the third to vanish. Put $\beta_i=|T_i|_a$, $\alpha=|S|_a$. The remaining three solutions give
\[
 L=\frac{p\beta_i-q}{|T_i|_b}=\frac{q\alpha-p}{|S|_b}>0,\qquad
 \beta_1\ne\beta_2 .
\]
Here $\beta_i=|t_i|+1$ and $\alpha=|s|+1$. Give $x,y,z$ weights $p,q,-L$. In~\eqref{aux} the respective weights of $a$ are $1,p,p,q$, and $b$ always weighs $-L$.

\step{Selecting an occurrence}
For the substitution $(a^p,a^q,b)$ let $H$ be the global maximum. It occurs at an $x$ or $y$ end. If a $y$ end on either side reaches $H$, switch to $(a,T_i,b)$. Since $K(T_i)\ge pk>q$, the new maximum exceeds $H$ and must occur inside $T_i$ on both sides. On each side the first maximizing $y$ is the first one at greatest starting weight, independently of $i$. Write $\Delta_x,\Delta_y$ for the differences of the counts before these two selected occurrences. Aligning the prefixes as in~\eqref{peak} and counting output $a$'s gives
\[
 \Delta_x+\beta_1\Delta_y=\Delta_x+\beta_2\Delta_y=0 .
\]
Thus both differences vanish. This contradicts the cut at the first meeting, since the projections start differently and the selected letters are the same.

Otherwise both sides first reach $H$ at $x$ ends. In $(S,a,b)$ we have $K(S)\ge q\ell>p$, so the same two $x$'s now contain the first maxima. Comparing the first and last solutions in~\eqref{aux} gives $p\Delta_x+q\Delta_y=\alpha\Delta_x+\Delta_y=0$. Since $q\alpha>p$, the same contradiction follows.
\end{proof}

\Needspace{10\baselineskip}
\section{A commuting pair in the configuration}\label{edge}
We next bound the number of representatives for which $x$ is the pivot and $h(z)$ contains several $b$'s. The same bound will cover an erasure when the end pairs differ and a commuting pair when they coincide.

\begin{lemma}\label{edgelemma}
Suppose~\eqref{inc} contains $R=(a^P,a^Q,b)$, $P>0$, $Q\ge0$. Fix $i>0$, $j\ge0$, with $Q=0$ if $j=0$. Among the representatives from Section~\ref{normal} of the form
\begin{equation}\label{except}
 h(x)=a,\quad h(y)=a^i W a^j,\quad h(z)=U_0,
 \qquad W,U_0\in b\{a,b\}^*\cap\{a,b\}^*b
\end{equation}
at most one has $|U_0|_b\ge2$.
\end{lemma}

The proof of Lemma~\ref{edgelemma} compares the same initial gaps in two substitutions. It will use the next lemma if one list repeats a block more often than the other. The only repetition we need to control is~\eqref{short}. The simple observation below includes its shortest possible value.
\begin{lemma}\label{repetition}
Let $L$ be a word and $k$ a letter absent from $L$. If an equation with constants in the single unknown $P'$ holds at two distinct values
\[
 P'_n=L(kL)^{n-1},\qquad n\ge1,
\]
then it holds for all $n$ at least as large as the smaller index.
\end{lemma}
\begin{proof}
Start at the smaller index $n_0$. Passing to $n_0+t$ inserts $(kL)^t$ at the end of each occurrence of the unknown in the common output. Mark every position where the last $|L|$ letters form $L$. Insertion at a marked position gives one new interval between marks per copy of $kL$. There is no intermediate mark because its window would contain $k$. At the end of the inserted block the window is again $L$. Every window ending later is therefore unchanged up to translation, even if it overlaps the insertion point. This accounts for all marks.

Regard the word of each interval as a single symbol. The initial and final fragments do not change. After deleting the symbol for $kL$ the remaining sequences are fixed, and the lengths of the intervening runs of that symbol are of the form $c+dt$. Equality at $0$ and one positive $t$ forces equality at all $t\ge0$. If $L=\eps$, mark every position, including the initial one, and use single letters as intervals.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{edgelemma}]
Suppose two such members exist and choose a reduced equation shared by them and $R$. By the comparison of the first $b$ its sides start as follows,
\[
 U=x^i z\cdots,\qquad
 V=\Big(\prod_{\nu=1}^f yx^{a_\nu}\Big)z\cdots,\qquad
 f\ge1,\quad a_\nu\ge0 .
\]
In the projection deleting $x$, all nonzero margins belong to $y$. Thus $[z,y]>0$ by Lemma~\ref{order}. Normalize~\eqref{area} by its first coordinate. This gives common weights $(1,\rho,\eta)$ where $\rho=Q/P$ by $R$. In $R$, comparison up to the first $z$ gives $i=f\rho+\sum a_\nu$. Set
\begin{equation}\label{cgaps}
 K_0=i+j-\rho,\quad
 c_\nu=i+j+a_\nu\ (\nu<f),\qquad c_f=j+a_f,\qquad C_0=c_1\cdots c_f .
\end{equation}
The deviations $c_\nu-K_0$ are nonnegative for $\nu<f$ and sum to zero over all $f$ letters. Unless $C_0$ is constant, $c_f<i+j$ and it is the only letter below $i+j$.

\step{Shortening the gap word}
At most one of our two members is double-power by Lemma~\ref{ratio}. For a member with $|W|_b=1$, let $P'$ be the gap word of $U_0$. The output lists begin with $P'$ and $C_0P'$, so $P'$ is a prefix of $C_0^\infty$. The output weights are $1,-K_0$ because $h(y)=a^iba^j$. Consequently
\begin{equation}\label{shortsum}
 \sum_{g\ \mathrm{in}\ P'}(g-K_0)=K_0+\eta .
\end{equation}
If $C_0$ is constant, its value is $K_0$, and a double-power member also has gap $c_1=K_0$ by the first external gap test. This contradicts Lemma~\ref{ratio}. Assume $C_0$ is nonconstant.

Put $L=c_1\cdots c_{f-1}$. If $|P'|\ge f$, its first letter below $i+j$ is in position $f$, and~\eqref{short} gives precisely $P'=L(c_f L)^{n-1}$. Temporarily replace every such $P'$ by $L$. The shortened word is both a prefix and a suffix of the original, is a prefix of $L$, and has the same sum in~\eqref{shortsum}. All its deviations are nonnegative.

\step{Two members with $|W|_b=1$}
The original gap words are nested as prefixes and also as suffixes. For the latter, read from the end. The projection ends in different letters, so one reversed list starts with the unknown and the other with an external letter. As before, this determines a common prefix up to the shorter length. Nesting persists under shortening since every long word starts and ends with $L$.

If the shortened lengths differ, the extra suffix in the longer word consists of $K_0$'s by~\eqref{shortsum}. The shorter word is a border of the longer one, so the length difference is a period. The longer word therefore consists entirely of $K_0$'s. If a shortening occurred, this would give $L$ constant of value $K_0$, hence $c_f=K_0$ as well. Without shortening, Lemma~\ref{ratio} gives the contradiction directly.

If the shortened lengths agree, the only distinct possibilities for the originals are two members of $L(c_f L)^{n-1}$, allowing $n=1$. Apply Lemma~\ref{repetition} to the gap equations of two shared equations. Their end runs are fixed, so all sufficiently large $n$ give common solutions. Their planes are distinct since $|h(y)|_b=1$ and $|h(z)|_b$ varies. This contradicts Lemma~\ref{planeslemma}(b).

\step{One double-power member}
Its gap is $m=c_1$ by Lemma~\ref{ratio}. Write $n_y=|h(y)|_b$, $n_z=|h(z)|_b$ for this member and put $\theta=n_z/n_y$, a noninteger. The output weight of $b$ is $(m-K_0)/n_y-m$, so
\[
 K_0+\eta=(\theta-1)(m-K_0).
\]
If $m=K_0$, the other member's shortened word consists entirely of $K_0$'s by~\eqref{shortsum}, leading to the preceding contradiction. Otherwise $m>K_0$. Let $r$ be the first index with $c_r\ne m$. In $V$ the first gap different from $m$ follows $r n_y$ copies of $b$. In $U$ it follows $s n_z+t n_y$ copies with $s\ge1,t\ge0$. Hence $\theta\le r$.

If the shortened length $b'$ is less than $r$, the sum in~\eqref{shortsum} is $b'(m-K_0)$, forcing $\theta=b'+1$. If $b'\ge r$, the sum is at least $(r-1)(m-K_0)$ and forces $\theta\ge r$. Both alternatives would make $\theta$ an integer.
\end{proof}

\Needspace{12\baselineskip}
\section{Different end pairs}\label{cross}
Name the initial pair $\{x,z\}$ and the final pair $\{y,z\}$. Orient each equation with $U$ starting in $x$, $V$ in $z$. Only $z$ could be erased. A nonerasing commuting pair would force the end pairs to coincide. For the other representatives the possibilities from~\eqref{normalform} are shown below. Here $W,T$ stand for words that start and end with $b$, possibly $b$ itself. Their values and the positive margins may depend on the row.
\[
\begin{array}{c|ccc}
\text{pivot}&x&y&z\\ \hline
 x & a & W & a^i T\\
 y & W & a & T a^j\\
 z & a^s W & T a^t & a
\end{array}
\]
\step{The pivot $z$}
With pivot $x$, the projection deleting $x$ starts with $y$ against $z$. By Lemma~\ref{order} there is no interior meeting. Therefore it ends with $z$ against $y$. These are also the actual last variables, and the first projection has strictly fewer $z$'s at each interior index. With pivot $y$, the projection starts with $x$ against $z$, again with strictly fewer $z$'s in the first side. It ends in $z$ against $x$, which implies that the actual last variables are $z$ against $y$.

A member with pivot $z$ cannot share an equation with an erasure of $z$, because its two projections deleting $z$ start differently. Suppose it shares one with a member of pivot $x$ or $y$. Deleting $z$ would give projections starting with $x$ against $y$ and ending with $x$ against $y$. Thus the first side's excess of $x$ goes from positive to negative before the end. Each step changes the difference by at most one. At the first return to zero the letters just read are $y$ against $x$. By Lemma~\ref{order}, at these cuts the first side has strictly more $z$'s. The counts of $x,y$ agree there.

Now delete the other pivot, $x$ or $y$, from these same prefixes. The second prefix is shorter. Its length is positive because at the meeting both prefixes contain both $x$ and $y$. Thus its length is an interior index. At this index the first side already has strictly more of the letter other than $z$. Its count cannot decrease on the way to the longer cut. This contradicts equality at the cuts. A pivot $z$ would therefore have to be common to all five, contrary to Proposition~\ref{fixed}.

\step{The pivots $x,y$}
If $W=b$ the member maps $x,y$ to distinct letters and we can use either pivot, by renaming the output letters. Otherwise place it in $\mC_x$ or $\mC_y$ according to the pivot. Here $|W|_b\ge2$. If $z$ is erased, the erasing member reads $(a,\eps,b)$ in the order $(x,z,y)$. Apply Lemma~\ref{edgelemma} with $Q=j=0$ in this order. Reverse and interchange $x,y$ for the second class. This gives $|\mC_x|,|\mC_y|\le1$. Including the erasure, at least three members then map $x,y$ to distinct letters, contrary to Lemma~\ref{anchor}(b). With no erasure, if one class is empty, all members admit the same pivot and Proposition~\ref{fixed} applies.

Suppose then that both classes occur. On any equation shared by one from each class the end comparisons give
\begin{equation}\label{crossends}
 U=x^i y\cdots z,\qquad V=z^\nu T_0\cdots xy^j,
 \qquad \nu\ge1,\quad T_0\in\{x,y\}.
\end{equation}
Here the indicated prefix and suffix may overlap. We claim that $i=j=1$. For the member of $\mC_y$, the internal gaps of $h(x)$ are at least $j$, as are those of $h(z)$ if present. This follows from (i) of Section~\ref{normal} when $h(z)=ba^j$ and from BM4 when both lists are nonempty. If $i\ge2$, the first zero gap in $U$ comes just after the first $h(x)$, after $|h(x)|_b$ copies of $b$. In $V$ a zero gap must follow an $h(x)$, and an $h(z)$ has already occurred. This is too late. Hence $i=1$. Reversal and exchange give $j=1$.

A final comparison at the first letter after the run $z^\nu$ selects a class whose internal gaps all equal $1$.
\begin{itemize}
\item If $T_0=y$, consider the chosen member of $\mC_x$. When $h(z)=ab$, comparison after the initial $a$ shows that $h(y)$ is a prefix of $B_1(\nu)h(y)$. It cannot cross the intervening $bb$, since its internal gaps are positive. Hence they are all $1$. In the double-power case the first external gap of $V$ is $1$ if $\nu\ge2$ and $0$ otherwise. It must equal the positive internal gap by Lemma~\ref{ratio}, so that gap is $1$.
\item If $T_0=x$, consider the member of $\mC_y$. For $h(z)=ba$, the word $h(x)$ is a prefix of $(ba)^\nu h(x)$ and hence of $(ba)^\infty$. In the double-power case the first external gap of $V$ is $1$ at either $zz$ or $zx$. Again the internal gaps are $1$.
\end{itemize}
If each class had a member violating this condition, choosing that pair would contradict both alternatives. By symmetry assume the condition holds throughout $\mC_y$.

\step{Changing the pivot}
In the free group on $a,b$ put $t=ba$. The images of a member of $\mC_y$ are $(t^P a^{-1},a,t^Q)$. The elements $t^P a^{-1}$ and $t$ form a basis since $a=(t^P a^{-1})^{-1}t^P$ and $(a,t)$ is a basis. Send this basis to $a,ab$. The resulting positive images are
\[
 \big(a,\ b(ab)^{P-1},\ (ab)^Q\big).
\]
This is an equivalent substitution, since a change of free basis preserves equality in both directions and positive words embed in the free group. The two counts $P,Q$ are unchanged and are coprime if both exceed one. All five now meet the hypotheses of Proposition~\ref{fixed} with pivot $x$. This excludes different end pairs.

\section{Equal end pairs}\label{equal}
Let both pairs be $\{x,y\}$ and orient the sides with $x$ first in $U$, $y$ first in $V$. We sort the chosen representatives as follows. A symbol $R$ denotes at most one member.
\begin{itemize}
\item $R=(a^p,a^q,b)$ as in~\eqref{comm}, including the possible erasures. A double-power member at pivot $z$ with positive gap $m$ is denoted by $D_z=(B_m(P),B_m(Q),a)$.
\item In $\mS_x$ the pivot is $x$ and the images have form~\eqref{except} with $i,j>0$. Write $\mB_x$ for the members with $h(z)=b$, and $\mA_x$ for the others. Thus $\mS_x=\mB_x\cup\mA_x$. The margins $i,j$ are common to the class.
\item Interchanging $x,y$ gives $\mS_y=\mB_y\cup\mA_y$, with margins $k,\ell>0$ on $h(x)$.
\end{itemize}
This covers Section~\ref{normal}. With pivot $z$ both other images have zero margins. If one is $b$ and the other contains both letters, exchange the output letters to obtain a member of $\mB_x$ or $\mB_y$. Conversely these two classes can always be represented at pivot $z$ with zero margins and one empty gap word. Choose one class for each member and keep that assignment fixed.

For $\mS_x$, deleting $x$ gives projections starting with $z$ against $y$. By Lemma~\ref{order} the order does not reverse. Thus their last letters are $y$ against $z$, and the actual ends are $y$ against $x$. The same orientation follows from $\mS_y$. On a shared equation, comparing the first and last $b$ gives
\begin{equation}\label{ends}
 U=x^iz\cdots zy^\ell,\qquad V=y^kz\cdots zx^j .
\end{equation}
As in~\eqref{crossends}, overlap is allowed.

\subsection{The members with several occurrences of \texorpdfstring{$b$}{b} in \texorpdfstring{$h(z)$}{h(z)}}
For $h\in\mA_x$ put $P=|h(y)|_b\ge1$, $Q=|h(z)|_b\ge2$, $\alpha=Q/P$, $R_0=a^iba^j$. In rows II and III of Table~\ref{types} set $d=i=j$, $e=k=\ell$, and in row II set $U_1=B_{2d}(e)$. The last column records the weight of $z$ whenever $(X,Y,Z)^{\mathsf T}\in\pl h$.

\begin{table}[htb]
\centering\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}cllll@{}}
\toprule
& Conditions & $h(y)$ & $h(z)$ & $Z$\\
\midrule
I & $k,\ell\ge2$, $\alpha\le\min(k,\ell)$ & $R_0^P$ & $B_{i+j}(Q)$ & $-(i+j)X+\alpha Y$\\[2pt]
II & $e\ge2$, $n\ge2$ & $R_0$ & $(U_1a^d)^{n-1}U_1$ & $-(n+1)dX+neY$\\[2pt]
III & $e=1$ & $(a^db)^Pa^d$ & $B_d(Q)$ & $-(1+\alpha)dX+\alpha Y$\\
\bottomrule
\end{tabular}
\caption{Forms in $\mA_x$ forced by~\eqref{ends}. Always $h(x)=a$ and $\gcd(P,Q)=1$.}
\label{types}
\end{table}
\begin{lemma}\label{typeslemma}
A member of $\mA_x$ solving an equation with~\eqref{ends} has a form in Table~\ref{types}. If both $\mS_x,\mS_y$ occur, then $|\mA_x|,|\mA_y|\le1$.
\end{lemma}
\begin{proof}
First suppose $P=1$. Comparing $x^iz$ with $y^kz$ and cancelling $a^i$ shows that $h(z)$ is a prefix of $B_{i+j}(k)a^j h(z)$. Hence it is a prefix of $(B_{i+j}(k)a^j)^\infty$. From the other end the reversed image is a prefix of $(B_{i+j}(\ell)a^i)^\infty$. If all gaps are at least $i+j$, they equal $i+j$ and $Q\le\min(k,\ell)$, giving I.

Otherwise the first short gap is $j$ after $k$ copies of $b$, and from the end it is $i$ after $\ell$ copies. By~\eqref{short} the two short gaps have the same size and the initial and terminal long blocks have the same length. Thus $i=j=d$, $k=\ell=e$. The repeated block is $B_{2d}(e)$, giving II for $e\ge2$ and III with $P=1$ for $e=1$.

Next suppose $P\ge2$. By Lemma~\ref{ratio} the first external gap of $V$ and last external gap of $U$ must both equal the internal gap. They are respectively $i+j$ or $j$ according as $k>1$ or $k=1$, and $i+j$ or $i$ according as $\ell>1$ or $\ell=1$. Thus $k=\ell=1$ with $i=j$, giving III, or $k,\ell\ge2$ with gap $i+j$. In the latter case the first gap different from $i+j$ in $V$ follows $kP$ copies of $b$. On the other side it follows at least $Q$ copies. Reading from the end also gives $Q\le\ell P$, proving I. The weight column follows by counting $a,b$ in the two displayed images.

For uniqueness, fix a member of $\mS_y$ and choose an equation shared with two putative members of $\mA_x$. The margins are fixed. Each of I and III allows at most one member by Lemma~\ref{ratio}. Row III is incompatible with either other row. Two different exponents in II would give infinitely many common planes for two shared equations by Lemma~\ref{repetition}, applied with $L=(2d)^{e-1}$ in the gap alphabet and $k$ there equal to $d$.

Finally suppose I and II coexist. Then $i=j=d$ and $k=\ell=e\ge2$. If $Q=eP$ in I, coprimality gives $P=1,Q=e$, so I is the $n=1$ instance of II and the same repetition argument applies. If $Q<eP$, look at the first external gap after the initial $z$ of $U=x^dz\cdots$. In I the right side is still inside the $eP$ copies of $b$ in $h(y^e)$ at the $Q$th gap, forcing that gap to be $2d$. In II it is the $ne$th gap. The right side starts with $h(y^e z)$, so after the first $e$ copies of $b$ one reads $n-1$ blocks $U_1$ before this gap. Its value is $d$. This is impossible since the external gap~\eqref{outer} is the same for both members. The argument for $\mA_y$ is symmetric.
\end{proof}

\subsection{Removing the cases with a common pivot}
Row III with $d=1$ has a useful second representation. Put $t=ab$ and $v=h(z)=a^{-1}t^Q$. The pair $v,t$ is a free basis since $a=t^Qv^{-1}$. Sending $v$ to $a$ and $t$ to $ba$ gives
\begin{equation}\label{transfer}
 \big(B_1(Q),B_1(P+Q),a\big).
\end{equation}
The counts $Q,P+Q$ are coprime. This is a representative with pivot $z$ as required in Proposition~\ref{fixed}.

If $D_z$ occurs, the first and last external gap tests force starts $xz^m$ and $yz^m$ and the corresponding reversed endings on any equation it solves. An erasure of $x$ or $y$ would leave different initial letters after projection, since $m>0$. Each member of $\mA_x$ or $\mA_y$ shares such an equation with $D_z$ and forces the ends to be $y$ against $x$. The runs of $x,y$ adjacent to the ends have length one, so~\eqref{ends} holds with $i=j=k=\ell=1$. By Lemma~\ref{typeslemma} and~\eqref{transfer} these members can use pivot $z$. The same holds for $\mB_x,\mB_y$, for $D_z$ itself and for any $R$ with positive exponents. This contradicts Proposition~\ref{fixed}.

Suppose only $\mS_x$ occurs among $\mS_x,\mS_y$. If $R$ is absent we already have a common pivot. If $R$ is present then $p>0$, since erasing $x$ would leave the different starts $z$ and $y$. Now Lemma~\ref{edgelemma} gives $|\mA_x|\le1$, forcing $|\mB_x|\ge3$ in contradiction with Lemma~\ref{anchor}(b). The other side is symmetric. With neither class present, $R$ alone cannot supply five members.

We are left with both classes present and possibly one $R$. If present, $R$ solves an equation with~\eqref{ends}, by choosing one member from each class. Hence $ip=kq$ and $jp=\ell q$, so $p,q>0$. If neither $\mA_x$ nor $\mA_y$ occurs then pivot $z$ is common. Thus at least one occurs. By Lemma~\ref{anchor}(b) and Lemma~\ref{typeslemma},
\begin{equation}\label{counts}
 |\mB_x|,|\mB_y|\le2,\qquad |\mA_x|,|\mA_y|\le1,\qquad
 |\mB_x|+|\mB_y|\ge2 .
\end{equation}

\section{How the heights determine the margins}\label{weights}
Each equation is solved by some member of $\mB_x$ or $\mB_y$ by~\eqref{counts}. Use its representation with pivot $z$ and zero margins. Deleting $z$ gives strict order by Lemma~\ref{order}, so $[x,y]>0$ for every equation. The four vectors~\eqref{area} therefore lie on one line with the same orientation. For an equation solved by $\mS_x$, deleting $x$ gives $[z,y]>0$. For one solved by $\mS_y$, deleting $y$ gives $[x,z]>0$. Reversing the sign of the common direction gives weights on all five planes with
\begin{equation}\label{sign}
 X>0,\qquad Y>0,\qquad Z<0 .
\end{equation}
These sign tests use only the order of occurrences in the original equation. All subsequent weights on images refer to the chosen representatives.

Following the use of first maxima in the proof of~\cite[Lemma~5.3]{NS}, we choose an occurrence in the original equation before evaluating it. For a fixed equation, Lemma~\ref{height} gives common values $M_x,M_y$ on its two sides, in the notation of~\eqref{peak}. On each side mark the first $y$ that ends at height $M_y$ and let $\pi_{U,y},\pi_{V,y}$ be the prefixes \emph{before} the marks. Say a solution aligns $y$ if the images of these two prefixes agree. Define alignment of $x$ similarly. At most one solution among the five can align a given letter, by Lemma~\ref{nocut}. The prefixes are proper and cannot both be empty.

\begin{lemma}\label{align}
For a reduced equation of~\eqref{inc} with weights~\eqref{sign}, if $M_y>M_x$, every solution in $\mS_x$ aligns $y$, as does $R$ if it solves the equation. If $M_y=M_x$, a solution in $\mS_x$ aligns $y$ whenever
\begin{equation}\label{overshoot}
 K(h(y))-Y>K(h(z)).
\end{equation}
The symmetric statements hold after interchanging $x,y$.
\end{lemma}
\begin{proof}
Suppose $M_y>M_x$. The total weight of either side is at most $M_x$ since one ends with $x$. Thus a $y$ reaching $M_y$ cannot be final. The next letter must be $z$, since the other two would increase the height. Conversely, any $z$ starting at $M_y$ follows such a $y$ since a preceding $z$ would have started even higher. So in $\mS_x$ all highest copies of $h(y)$ and $h(z)$ are paired in the same blocks $h(yz)$. Copies of $h(x)=a$ cannot reach $M_y$. The first maximum of the common output therefore occurs at the same offset in the first such $h(yz)$ on both sides. Cancelling this offset gives the desired alignment, illustrated in Figure~\ref{peaks}. For $R$ the images of $x,y$ increase strictly throughout and $h(z)=b$ decreases the height, giving the same conclusion.

In a tie put $H=M_x=M_y$. No $z$ starts above $H$. By~\eqref{overshoot} and~\eqref{peak} the maximum inside a highest copy of $h(y)$ exceeds both $H$ and the maximum in any $h(z)$. The same cancellation applies.
\end{proof}

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=.92cm,y=.57cm,>=Latex]
 \fill[wash] (3,-2.78) rectangle (7,2.22);
 \foreach \y in {0,1,2}{
  \draw[slate!32] (0,\y)--(11,\y);
  \node[left,slate] at (0,\y){\small$\y$};}
 \foreach \x in {0,...,11}{\draw[slate!18] (\x,0)--(\x,2.13);}
 \draw[accent,line width=1.15pt] (0,0)--(1,1)--(2,0)--(3,1)--(4,2)--(5,1)--(6,2)--(7,1)--(8,0)--(9,1)--(10,0)--(11,1);
 \draw[umber,dashed,thick] (4,2)--(4,-.76);
 \fill[umber] (4,2) circle[radius=2.35pt];
 \draw[->,slate] (4.88,2.64) node[right,ink]{\small$M_y=2$} --(4.1,2.08);
 \foreach \x/\t in {0/a,1/b,2/a,3/a,4/b,5/a,6/b,7/b,8/a,9/b,10/a}
  \node at (\x+.5,-.44){$\t$};
 \node[left] at (-.12,-1.25){$U$};
 \node[left] at (-.12,-2.15){$V$};
 \foreach \u/\v/\t in {0/1/x,1/2/z,2/3/x,3/6/y,6/7/z,7/8/z,8/11/y}
  {\draw[slate] (\u,-.8) rectangle (\v,-1.7); \node at ({(\u+\v)/2},-1.25){$\t$};}
 \foreach \u/\v/\t in {0/3/y,3/6/y,6/7/z,7/8/z,8/9/x,9/10/z,10/11/x}
  {\draw[slate] (\u,-1.7) rectangle (\v,-2.6); \node at ({(\u+\v)/2},-2.15){$\t$};}
 \draw[ink,line width=1.55pt] (3,-.8)--(3,-2.6);
 \draw[decorate,decoration={brace,mirror,amplitude=4pt},slate] (0,-2.84)--(3,-2.84) node[midway,below=5pt,ink]{$h(xzx)=h(y)$};
 \draw[decorate,decoration={brace,mirror,amplitude=4pt},slate] (3,-2.84)--(7,-2.84) node[midway,below=5pt,ink]{$h(yz)$};
\end{tikzpicture}
\caption{For $h=(a,aba,b)$ with weights $1,-1$ on $a,b$, the output first reaches height $2$ after the fourth letter. Stepping back one letter to the start of the selected $h(yz)$ identifies $h(xzx)$ with $h(y)$. The later peak at position six does not change the selection.}
\label{peaks}
\end{figure}

On reversal we reverse both sides and every image, then exchange sides to restore the orientation. The count matrices, weights, balance and reduction remain unchanged. The marked occurrences are then selected from the other end. We refer to $M_x=M_y$ for both readings as equality in both directions.

\Needspace{9\baselineskip}
We now use the two parts of Lemma~\ref{align} in succession. For the combinations of solutions below, unequal maxima force two solutions to align the same letter. Once the maxima agree, unequal weights of the initial runs can force the same contradiction.
\begin{lemma}\label{rigidity}
Suppose an equation is solved by two members of each of $\mS_x,\mS_y$, or by $R$ and at least one member of each class. Then $M_x=M_y$ in both directions and
\begin{equation}\label{margins}
 iX=kY,\qquad jX=\ell Y .
\end{equation}
If the solutions of this equation include a member of $\mA_x$ and one of $\mB_x$, or the pair with $x,y$ exchanged, then
\begin{equation}\label{rigid}
 i=j=d,\qquad k=\ell=e,\qquad Z=-dX=-eY .
\end{equation}
\end{lemma}
\begin{proof}
An inequality between $M_x$ and $M_y$ would make two solutions align the same letter by Lemma~\ref{align}. Apply the same argument in reverse. In the case of $R$, the equalities $ip=kq$, $jp=\ell q$ already give~\eqref{margins} since $X:Y=p:q$.

To treat two solutions in each class, suppose $iX>kY$. We show~\eqref{overshoot} for every solution in $\mS_x$. In $\mB_x$, the prefix $a^i$ of $h(y)$ gives $K(h(y))\ge iX>Y$ and $K(h(z))=0$. For $\mA_x$ use Table~\ref{types}.
\begin{itemize}
\item In I put $\kappa=Y/P$. In fact the weaker inequality $iX>\alpha Y=Q\kappa$ suffices, and it follows from $\alpha\le k$. The weight of $b$ is $\kappa-(i+j)X<0$. The maximum in $h(z)$ is attained just before its last $b$, and the last copy of $R_0$ in $h(y)$ gives
\[
 K(h(z))=(Q-1)\kappa<iX-\kappa\le K(h(y))-Y .
\]
\item In II, $dX>eY$ makes the weight $eY-dX$ of $U_1a^d$ negative. Within the first $U_1$, successive heights just before $b$ differ by $Y$. Hence $K(h(z))=(e-1)Y<dX-Y\le K(h(y))-Y$.
\item In III, $dX>Y$ gives weight $(Y-dX)/P<0$ on $a^db$. Thus $K(h(z))=0<dX-Y\le K(h(y))-Y$.
\end{itemize}
Two solutions would now align $y$, a contradiction. Interchanging $x,y$ excludes the reverse inequality, and reversal proves the second equality of~\eqref{margins}.

Finally take solutions from both $\mA_x$ and $\mB_x$. In I, $iX=kY\ge2Y$, so the $\mB_x$ solution aligns $y$. The calculation for I therefore rules out $iX>\alpha Y$, and in reverse it rules out $jX>\alpha Y$. Since $\alpha\le\min(k,\ell)$ we obtain $k=\ell=\alpha$ and $i=j$. Rows II and III already have equal margins at each end. Substituting $dX=eY$ in the last column, with $\alpha=e$ in I and $e=1$ in III, gives~\eqref{rigid} in all three rows.
\end{proof}

\section{The first gap not divisible by the margin}\label{finish}
We first complete the comparison of four specific classes. The key is to choose a gap using only the word $v$ or $u$ below. The equations used to compare those two choices may then be different.

\begin{lemma}\label{fourtypes}
Under~\eqref{rigid}, if both $\mB_x,\mB_y$ occur then $X=Y$ and $d=e$. The four classes $\mA_x,\mB_x,\mA_y,\mB_y$ cannot all occur.
\end{lemma}
\begin{proof}
Choose $(a,v,b)\in\mB_x$ and $(u,a,b)\in\mB_y$. The ratios
\[
 \frac{Y}{X}=|v|_a-d|v|_b,\qquad \frac{X}{Y}=|u|_a-e|u|_b
\]
are positive integers, so both are one. Hence $X=Y$, $d=e$. If $d=1$, then $e=1$ as well. Only row III of Table~\ref{types} and its symmetric counterpart can occur. By~\eqref{transfer} both $\mA$ classes can now use pivot $z$, as can every other member. This contradicts Proposition~\ref{fixed}.

Suppose $d\ge2$ and both $\mA$ classes occur. The word $v$ starts and ends in exactly $d$ copies of $a$, and $|v|_a=1+d|v|_b\equiv1\pmod d$. Thus at least one internal gap between consecutive $b$'s is not divisible by $d$. Let $r$ be the number of $b$'s preceding the first such gap. Define $s$ likewise for $u$. In particular,
\[
 1\le r<|v|_b,\qquad 1\le s<|u|_b .
\]
For example, at $d=2$ the word $a^2ba^2baba^2$ has gaps $2,1$ and gives $r=2$. Zero gaps cause no ambiguity, since zero is divisible by $d$.

Choose an equation shared by the two selected substitutions and an $h\in\mA_x$. Its sides begin with $x^dz$ and $y^dz$. In $(a,v,b)$ the first gap not divisible by $d$ on the right occurs after exactly $r$ copies of $b$, within the first $v$. On the left these first $r$ copies must all come from literal $z$'s. Indeed, the left side already starts its output with $a^db$. If a first copy of $v$ contributed to these $r$ letters $b$, it would start after at least one of them. Since $|v|_b>r$, the gap after the $r$th $b$ would lie inside this $v$ at an index strictly below $r$, a contradiction.

Therefore on the left this gap follows the $r$th literal $z$, either before the next $z$ or at the entrance to the first $y$. The earlier gaps and this gap are all external. By the symmetric argument with $(u,a,b)$, on the right at least $s$ literal $z$'s occur before the first $x$.

Switch to $h$ and put $P=|h(y)|_b$, $Q=|h(z)|_b$. By Table~\ref{types} every internal gap of $h(y),h(z)$ is divisible by $d$, and the margins have not changed. On the left the first gap not divisible by $d$ therefore follows exactly $rQ$ copies of $b$. On the right such a gap requires an intervening $x$ by~\eqref{outer}. Before the first $x$ we already have $y^d$ and at least $s$ occurrences of $z$. Counting the $b$'s in the same output gives
\begin{equation}\label{opp}
 rQ\ \ge\ dP+sQ\qquad\Longrightarrow\qquad r>s .
\end{equation}
Keep the same $u,v$ and replace the third substitution by a member of $\mA_y$. The three still share an equation by~\eqref{inc}. It may be a different equation, but $r,s$ depend only on $v,u$ and $d$. Interchanging the roles of the sides therefore gives $s>r$ for the same two integers. This contradiction excludes the four classes.
\end{proof}
The small prefix in Figure~\ref{shift} illustrates why the index is multiplied by $Q$ and the exceptional gap itself is unchanged.
\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=.96cm,y=.98cm,>=Latex]
 \foreach \x/\str/\width in {0/{x^2}/1.55,1.55/{z}/2.6,4.15/{x^2}/1.55,5.7/{z}/2.6,8.3/{x}/1.15,9.45/{z}/2.6}{
   \draw[slate!47] (\x,.08)--(\x,3.24);
   \node[ink] at ({\x+\width/2},2.97){$\str$};}
 \draw[slate!47] (12.05,.08)--(12.05,3.24);
 \fill[wash] (8.34,.1) rectangle (9.41,2.48);
 \draw[slate] (0,2.51)--(12.05,2.51);
 \node[anchor=east,ink] at (0,2.97){$P_0$};
 \node[anchor=east,ink] at (0,2.02){$g(P_0)$};
 \node[anchor=east,ink] at (0,.65){$h(P_0)$};
 \foreach \x in {.775,4.925}{
  \node at (\x,2.02){$a^2$};
  \node at (\x,.65){$a^2$};}
 \foreach \x in {2.85,7,10.75}{
  \node at (\x,2.02){$b$};
  \node at (\x,.65){$b\,a^4\,b$};}
 \foreach \y in {2.02,.65}{
  \node[umber] at (8.875,\y){$\boldsymbol a$};
  \draw[umber,thick] (8.60,\y-.35)--(9.15,\y-.35);}
 \draw[decorate,decoration={brace,mirror,amplitude=3.5pt},slate] (1.58,1.62)--(8.25,1.62)
 node[midway,below=4pt,ink]{\small$r=2$};
 \draw[decorate,decoration={brace,mirror,amplitude=3.5pt},slate] (1.58,.19)--(8.25,.19)
 node[midway,below=4pt,ink]{\small$rQ=4$};
\end{tikzpicture}
\caption{A prefix calculation for $d=2$. Here $g(x)=h(x)=a$, $g(z)=b$ and $h(z)=ba^4b$. The underlined $a$ is the first gap of odd length in both images of $P_0=x^2zx^2zxz$. The braces count the preceding $b$'s.}
\label{shift}
\end{figure}

\subsection*{Completion of the upper bound}
\begin{proof}[Conclusion of the proof of Proposition~\ref{obstruction}]
By~\eqref{counts}, each of $\mS_x,\mS_y$ has at most three members, and some $\mA$ class occurs. Interchange $x,y$ to make $\mS_x$ the larger class, or in a tie the one containing a member of $\mA_x$. We can choose a witness $h_j$ so that $E_j$ has one solution in $\mA_x$ and one in $\mB_x$. The last column below lists the two remaining solutions by class.
\[
\begin{array}{@{}cccc@{}}
\toprule
(|\mS_x|,|\mS_y|) & R\text{ present} & \text{choose }h_j\text{ in} & \text{other two solutions of } E_j \\
\midrule
(3,2) & \text{no} & \mB_x & \mS_y,\mS_y\\
(3,1) & \text{yes} & \mB_x & \mS_y,R\\
(2,2) & \text{yes} & \mS_y & \mS_y,R\\
\bottomrule
\end{array}
\]
In the first two rows $\mS_x$ consists of one member of $\mA_x$ and two of $\mB_x$. In every row the class from which we choose has two members, so we can avoid $h_0$. Thus Lemma~\ref{rigidity} gives~\eqref{rigid} and equality of the maxima in both directions for $E_j$.

\step{With $R$}
For $(a,v,b)\in\mB_x$ we have $q/p=Y/X=|v|_a-d|v|_b$. This is an integer, so $p=1$. Since $R$ now fixes $x,z$ to distinct letters, Lemma~\ref{anchor}(b) allows at most one member in $\mB_x$. This leaves only $(2,2)$. There is then a member of $\mB_y$, so Lemma~\ref{fourtypes} gives $X=Y$ and excludes $\mA_y$. Thus $p=q=1$, and $R$ and the two members of $\mB_y$ contradict Lemma~\ref{anchor}(b) on $y,z$.

\step{Without $R$}
We are in the first row. At least one of the two members of $\mS_y$ lies in $\mB_y$. By Lemma~\ref{fourtypes} we have $X=Y$, $d=e$, and both members lie in $\mB_y$. If $d=1$, then~\eqref{transfer} gives a common pivot $z$, contrary to Proposition~\ref{fixed}. If $d\ge2$, the prefix $a^d$ of the image of $x$ has weight $dY>X$ in both members, while $K(h(z))=0$. By Lemma~\ref{align} both align $x$ in $E_j$, contrary to Lemma~\ref{nocut}.

These cases exhaust~\eqref{counts}. The five substitutions in~\eqref{inc} cannot exist, which excludes the putative nonperiodic common solution.
\end{proof}

\section{Further questions}\label{future}
How short can an extremal system be if the witnesses are allowed to vary? Minimize the maximum side length over independent quadruples. Table~\ref{checks} gives an upper bound of $637$, and Appendix~\ref{shortest} explains why varying only the equations cannot improve it with these witnesses. One way to seek a global minimum is to enumerate quadruples of reduced balanced equations up to simultaneous renaming and reversal, allowing exchange of sides in each equation. For each omitted equation one would test simultaneous equality on the other three and inequality on the omitted one.

A structural question is whether all extremal systems admit a choice of four witnesses that agree on the same two noncommuting images up to equivalent representatives. The example here has this property. The proof of Lemma~\ref{anchor} explains why a fifth nonperiodic solution would obstruct it. Studying four witnesses without that fifth solution would test how much of the construction is forced by extremality.

\section*{Acknowledgments}
This work was supported by JST BOOST, Grant Number JPMJBS2406. OpenAI's ChatGPT and Codex were used in the search for the construction, the development and checking of the upper-bound argument, the preparation of the verification programs and figures, and the drafting and revision of the English and Japanese texts.

\appendix
\section{An alternative proof by selecting residue classes}\label{phase}
The proof above uses the two words $u,v$ in Lemma~\ref{fourtypes}. Here is a second argument for the last contradiction. It applies more generally to the following two families, without any witnesses in $\mB_x$ or $\mB_y$.
\begin{proposition}\label{phaseresult}
Fix $d,e\ge1$. In the free group on $x,y$, define
\[
 Z_n=x^{-d}(y^e x^{-d})^n,\qquad
 Z'_m=y^{-e}(x^d y^{-e})^m\qquad(n,m\ge1).
\]
If a word equation becomes an identity on replacing $z$ by some $Z_n$ and also on replacing it by some $Z'_m$, then it becomes an identity for every $Z_j$ and every $Z'_j$, $j\ge1$.
\end{proposition}
\begin{proof}
For $0\le c<d$ and $0\le f<e$ put
\[
 F_c(s)=\left\lfloor\frac{s+c}{d}\right\rfloor,\qquad
 G_f(s)=\left\lfloor\frac{s+f}{e}\right\rfloor .
\]
In the original word keep every $z$. Keep an $x$ precisely when reading it increases $F_c$ of the running $x$ count, and use $G_f$ similarly for $y$. This selects one residue class of the occurrences of each letter.

\step{Passing to unit exponents}
After expansion by $Z_n$, all $y$ steps are positive, while $x$ steps may have either sign. A reduced word is determined by the signed $x$ count before each $y$ and the terminal signed count, since only $x$ steps can cancel. Transform the two running counts by $F_c,G_f$, retaining a signed step exactly when the corresponding value changes. Equal reduced words remain equal. Indeed, the selected $y$ indices agree, and their preceding transformed $x$ counts and the terminal counts agree.

Each occurrence of $x^{-d}$ gives exactly $x^{-1}$, and each $y^e$ gives $y$. The two changes in the counts caused by a whole $Z_n$ are multiples of $d,e$, respectively. They do not affect the selection of the original $x,y$ letters. Thus selecting after expansion is the same as selecting in the original word and then replacing $z$ by $x^{-1}(yx^{-1})^n$. The analogous statement for $Z'_m$ follows by interchanging the letters.

\step{Two ratios}
For each choice of residues, the selected equation now holds in the free basis $t,z$ under two assignments of the form
\[
 x=t^p z^{-1},\qquad y=t^q z^{-1},\qquad p,q>0 .
\]
Indeed, take $t=yx^{-1}$ in the first expansion, giving $(p,q)=(n,n+1)$. In the second take $t=xy^{-1}$, giving $(p,q)=(m+1,m)$. For example, in the first case $z=x^{-1}t^n$, so $x=t^nz^{-1}$ and $y=tx$. Conversely these expressions give back $t=yx^{-1}$ and $z=x^{-1}t^n$. The second case is symmetric. In either expanded side, the $z$ exponents between positive $t$ powers are independent of $p,q$. Merge neighboring $t$ powers precisely where the intervening exponent is zero. The remaining $t$ exponents are positive linear forms in $p,q$. Equality at two distinct ratios forces equality of each pair of these linear forms. Thus the selected equation holds for all $p,q>0$.

\step{Restoring every occurrence}
Fix $j\ge1$ and take $p=j,q=j+1$. By the commutation proved above, every selection in the two expansions by $Z_j$ gives equal reduced words. The total numbers of $y$'s agree by summing the selected totals over $f$. For any $y$ choose the unique $f$ retaining it. All the values $F_c(s)$ of the preceding signed $x$ count agree on the two sides. Their sum is $s$, since
\[
 \sum_{c=0}^{d-1}F_c(dk+r)=(d-r)k+r(k+1)=dk+r
 \qquad(k\in\ZZ,\ 0\le r<d).
\]
This also recovers negative counts and the terminal count. The original expansions by $Z_j$ therefore agree. The same proof with $x,y$ exchanged gives $Z'_j$.
\end{proof}

To apply this result after~\eqref{rigid} with $d,e\ge2$, note that in I the weight identity forces $\alpha=e$ and hence $P=1,Q=e$. This is II with $n=1$. In both rows the substitution on the $x$ side is obtained from $Z_n$ by $x=a$, $y=a^dba^d$, a free basis. Indeed $y^ex^{-d}=a^d B_{2d}(e)$. The other class gives $Z'_m$ in the same manner. If both occurred, two shared equations would hold at every $Z_j$. These give positive solutions by the same specialization, with $b$ counts $(0,1,ej)$ and hence distinct planes. This contradicts Lemma~\ref{planeslemma}(b) and gives the promised alternative to~\eqref{opp}.

\section{Shortest equations for the four fixed substitutions}\label{shortest}
This appendix concerns only the size of the example. Neither the lower nor the upper bound in Theorem~\ref{main} requires a search.
\begin{proposition}\label{minclaim}
Fix the substitutions $h_W=(x,y,W)$ of Section~\ref{lower}. For each $W=A,B,C,D$, the shortest nontrivial equation solved by the other three substitutions has side length $61,637,196,25$, respectively. In each case $E_W$ is the unique minimizer up to exchange of sides, and it fails at $h_W$.
\end{proposition}
\begin{proof}[Proof by finite enumeration]
Fix the three substitutions and denote their images of $z$ by $w_1,w_2,w_3$, in increasing order of length. In any equation they solve, comparison of lengths at two distinct values of $|w_i|$ gives equal input lengths and equal counts of $z$. Comparing letter counts then gives balance. Let $M$ be the proposed minimum. By Proposition~\ref{construction}, $E_W$ has length $M$ on each side. We prove that, up to orientation, it is the only nontrivial equation of side length at most $M$ solved by all three.

In a shortest nontrivial equation the first letters differ, and so do the last letters. All three $w_i$ start and end with $x$. Thus orient the starts as $z$ against $x$. At any equal interior input length, the first prefix $P$ contains strictly more $z$'s than the second prefix $Q$. Otherwise at the first return to equal $z$ counts, all corresponding output lengths would agree and the two prefixes would give a shorter nontrivial equation. In particular the final letters are $x$ against $z$. Length one is impossible since at least one $w_i$ has length greater than one.

At such a cut the output on the left extends the output on the right. Store the triple of remainders $r_i$ given by $h_{w_i}(P)=h_{w_i}(Q)r_i$. If $\Delta=|P|_z-|Q|_z$, then $|r_i|=\Delta(|w_i|-1)$. Thus a coordinate for $w_i=x$ stays empty even at an interior cut. Its transition simply requires that either both next letters are $y$ or neither is. The coordinate for the longest $w_i$ is empty only when $\Delta=0$. At depth one the remainders are the $w_i$ with the first $x$ removed. For the next pair $a_0,b_0\in\{x,y,z\}$ require
\[
 r_i h_{w_i}(a_0)=h_{w_i}(b_0)r'_i\qquad(1\le i\le3).
\]
Keep the new triple only when all three suffixes $r'_i$ exist. In a breadth-first search store the first depth of each triple and the number of paths to it at that depth, counting distinct letter pairs separately. Add counts on ties and truncate at two. Process a layer only after the preceding layer is complete.

One necessary test keeps the enumeration small. From the shorter side, some common continuation must match each nonempty $r_i$ until at least one runs out. After reading $k$ letters $z$ and $t$ other letters the offsets are $k|w_i|+t$. A step to $(k,t+1)$ is possible if the next letters agree. A step to $(k+1,t)$ is possible if each $w_i$ and the unread part of the corresponding $r_i$ agree up to the end of the shorter word. Start at $(0,0)$ and discard the triple only when no such path reaches the end of any initially nonempty remainder. Indeed, in an actual equation the unread part of the right side must reproduce each of the three remainders before it can finish. Its initial letters trace a path passing this test.

\step{Joining at a cut}
Take $f=\lfloor M/2\rfloor$ and $g=M-f$. Collect the triples at depths $1$ through $f$ from the front. For the back, exchange the two sides and reverse all words including the $w_i$, search to depth $g$, then reverse each remainder back. The two paths can be joined exactly when the triples agree. Indeed, for prefixes $P,Q$ and suffixes $S,T$ the two conditions are
\[
 h_{w_i}(P)=h_{w_i}(Q)r_i,\qquad h_{w_i}(T)=r_i h_{w_i}(S)
 \qquad(1\le i\le3).
\]
These give $PS=QT$ under all three substitutions. Conversely, a shortest equation of length $N\le M$ can be split after $\min(f,N-1)$ letters. Its two nonempty parts are within the depth limits and give the same triple. Both paths must be shortest paths to their states, since replacing one by a shorter path would still give a nontrivial equation, starting with $z$ against $x$. The same replacement argument applies at every intermediate state.

For example, cut $E_D$ after $12$ input letters. The left prefix contains five occurrences of $z$ and the right prefix contains none. For $A,B,C$ the three delays therefore have lengths $0,15,60$. Figure~\ref{join} shows how the middle one is read from either end.
\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=.31cm,y=.71cm,>=Latex]
  \fill[wash] (12,0) rectangle (27,2);
  \foreach \i in {0,12,27,40}
    {\node[above,slate] at (\i,2.06){\small$\i$};}
  \draw[slate,thick] (0,0) rectangle (40,2) (0,1)--(40,1);
  \draw[ink,line width=1.2pt] (27,1)--(27,2) (12,0)--(12,1);
  \draw[umber,densely dashed,thick] (12,2)--(12,1) (27,1)--(27,0);
  \node[ink] at (15.5,1.5) {$h_B(P)$};
  \node[ink] at (33.5,1.5) {$h_B(S)$};
  \node[ink] at (6,.5) {$h_B(Q)$};
  \node[ink] at (23.5,.5) {$h_B(T)$};
  \draw[decorate,decoration={brace,mirror,amplitude=4pt},umber,thick]
     (12,-.1)--(27,-.1) node[midway,below=5pt,ink]{$r_2=\mathtt{xxxyxyxxyxxxyxy}$};
\end{tikzpicture}
\caption{The two factorizations of the common output of $E_D$ at $z=B$. The solid interior lines mark the cuts. The numbers count letters already read. Letters $13$ through $27$ form both a suffix of $h_B(P)$ and a prefix of $h_B(T)$.}
\label{join}
\end{figure}

The table gives the numbers of distinct triples retained over all layers. The accompanying program \texttt{shortest.cpp} uses full word comparisons. A second implementation, \texttt{verify\_shortest.py}, counts paths without truncation. No all-empty triple was reached. In each row there is exactly one common triple. The last two columns give its first depths and the numbers of paths at those depths.
\[
\begin{array}{@{}crrr|rrr|cc@{}}
\toprule
W&M&f&g&\text{front}&\text{back}&\text{common}&\text{depths}&\text{paths}\\
\midrule
 A&61&30&31&4\,175&3\,657&1&(30,31)&(1,1)\\
 B&637&318&319&110\,536&114\,245&1&(318,319)&(1,1)\\
 C&196&98&98&2\,240&2\,217&1&(98,98)&(1,1)\\
 D&25&12&13&33&39&1&(12,13)&(1,1)\\
\bottomrule
\end{array}
\]
Thus the minimum is $f+g=M$. Every minimizer splits at depth $f$, and the two paths are unique. This proves the claim.
\end{proof}

\step{Check from one end}
The program \texttt{oneway.py} reconstructs the shortest equations without using a backward search. At input depth $n$ it tests whether a right continuation can cover \emph{all} current remainders, ignoring each as soon as it runs out. In the test on $(k,t)$ one may impose
\[
 t+\Delta\le M-n .
\]
Indeed, the entire right continuation must contain $\Delta$ more occurrences of $z$ than the left continuation. This leaves room for at most $M-n-\Delta$ other letters. The first return to the all-empty triple, counted after completing its layer, gives a single path in each case. The numbers of distinct triples retained, including the initial triple and the return, are $95$, $5495$, $1061$ and $35$ in the order $A,B,C,D$. The reconstructed equations agree with Section~\ref{lower} up to exchange of sides.

\end{document}